\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[margin=30mm]{geometry}
\usepackage{flafter}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[
  backend=biber,
  style=numeric,
  sorting=nyt,
  giveninits=true,
  maxbibnames=99,
  isbn=false,
  doi=true,
  eprint=true,
  url=true
]{biblatex}
\renewbibmacro{in:}{\ifentrytype{article}{}{\printtext{\bibstring{in}\intitlepunct}}}
\DeclareFieldFormat[article,incollection,book,thesis,misc]{title}{\mkbibemph{#1}}
\DeclareFieldFormat{journaltitle}{#1}
\DeclareFieldFormat{booktitle}{#1}
\DeclareFieldFormat[article]{volume}{\mkbibbold{#1}}
\DeclareFieldFormat[article]{number}{\bibstring{number}~#1}
\DeclareFieldFormat[article]{pages}{#1}
\renewbibmacro*{journal+issuetitle}{%
  \usebibmacro{journal}%
  \setunit*{\addspace}%
  \iffieldundef{series}
    {}
    {\newunit
     \printfield{series}%
     \setunit{\addspace}}%
  \printfield{volume}%
  \setunit*{\addspace}%
  \usebibmacro{issue+date}%
  \setunit{\addcomma\space}%
  \printfield{number}%
  \setunit{\addcomma\space}%
  \printfield{eid}%
  \newunit}
\AtEveryBibitem{%
  \clearfield{issn}%
  \clearfield{pagetotal}%
  \ifboolexpr{not test {\iffieldundef{doi}} or not test {\iffieldundef{eprint}}}{\clearfield{url}}{}%
}
\usepackage[hidelinks]{hyperref}
\definecolor{figblue}{HTML}{175585}
\definecolor{figred}{HTML}{A13C28}
\definecolor{figgreen}{HTML}{267151}
\tikzset{
  fig vertex/.style={circle,draw,inner sep=0pt,minimum size=4.2mm,font=\scriptsize,fill=white},
  fig source/.style={fig vertex,draw=figblue,fill=figblue!10},
  fig sink/.style={fig vertex,draw=figgreen,fill=figgreen!10},
  fig omitted/.style={fig vertex,dashed,draw=figred,text=figred},
  fig arrow/.style={-{Stealth[length=1.65mm]},semithick},
  fig edge/.style={line width=.55pt},
  fig label/.style={font=\small,align=center},
  fig grid/.style={step=1,gray!24,very thin}
}

\newcommand{\permutationaxes}[2]{%
  \draw[fig grid] (1,1) grid (#1,#1);
  \foreach \i in {#2} {
    \node[font=\tiny,below] at (\i,.73) {\i};
    \node[font=\tiny,left] at (.74,\i) {\i};
  }
  \node[font=\scriptsize,below] at ({(#1+1)/2},.12) {position};
  \node[font=\scriptsize,rotate=90,above] at (.07,{(#1+1)/2}) {value};
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Av}{Av}
\newcommand{\KL}{\mathrm{KL}}
\newcommand{\pat}[1]{\mathord{\text{\ttfamily #1}}}
\newcommand{\Z}{\mathbb Z}

\title[Finite pattern bases for bounded values of Kazhdan--Lusztig polynomials]
  {Finite pattern bases for bounded values of Kazhdan--Lusztig polynomials}
\author{Taiyo Kodama}
\email{kodama.taiyo.43c@st.kyoto-u.ac.jp}
\hypersetup{pdftitle={Finite pattern bases for bounded values of Kazhdan--Lusztig polynomials},
  pdfauthor={Taiyo Kodama},
  pdfkeywords={Kazhdan--Lusztig polynomials, pattern avoidance, symmetric groups, Schubert varieties, Hecke algebras, inversion graphs}}
\date{}
\subjclass[2020]{05A05, 05E10, 14M15, 20C08}
\keywords{Kazhdan--Lusztig polynomials, pattern avoidance, symmetric groups, Schubert varieties, Hecke algebras, inversion graphs}

\begin{document}
\begin{abstract}
Let \(P_{e,w}(q)\) be the Kazhdan--Lusztig polynomial indexed by a
permutation \(w\) and the identity \(e\) in its symmetric group. For each
positive integer \(m\), let \(B_m\) consist of the permutations \(w\) with
\(P_{e,w}(1) > m\) and \(P_{e,u}(1) \le m\) for every proper pattern \(u\) of
\(w\). We prove that \(B_m\) is finite, answering a question of Billey and
Weed.

Contracting each maximal decreasing interval of consecutive positions and
consecutive values in \(w\) gives its descending core \(\rho(w)\). We prove
that \(|\rho(w)| \le 15m - 3\) for all \(w \in B_m\). When the inversion graph
of \(\rho(w)\) is \(2\)-connected, this bound follows from the linear
coefficient of Kazhdan--Lusztig polynomials (the cycle rank of the Hasse
diagram of the inversion poset) and the structure of this diagram; otherwise, a
product formula along a shared decreasing subsequence reduces the bound to
smaller values of \(m\). For each fixed core, the interval-length vectors of
elements in \(B_m\) form an antichain under coordinatewise comparison, so
Dickson's lemma gives finiteness.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

For \(n \ge 0\), let \(S_n\) be the symmetric group of permutations of
\(\{1,\ldots,n\}\) in one-line notation (\(S_0\) consists of the empty
permutation), and call \(|w| = n\) the \emph{size} of \(w \in S_n\). Given
\(U \subseteq \{1,\ldots,n\}\), let \(w|U\) denote the permutation obtained by
reading the entries of \(w\) at \(U\) in increasing position order and
replacing their values by their relative ranks in \(\{1,\ldots,|U|\}\). A
permutation \(u\) is a \emph{pattern} of \(w\), written \(u \preceq w\), if
\(u = w|U\) for some \(U \subseteq \{1,\ldots,|w|\}\); write \(u \prec w\)
when \(u \preceq w\) and \(u \ne w\). For example,
\(\pat{927315864}|\{1,2,3,4,5,6\} = \pat{625314}\). The \emph{avoidance class}
of a set \(E\) of permutations is
\[
  \Av(E) = \{w \in \textstyle\bigcup_{n\ge 0} S_n : b \npreceq w \text{ for all } b \in E\}.
\]

Let \(s_i = (i,i+1)\) (\(1 \le i < n\)) be the standard Coxeter generators of
\(S_n\), with composition \((xy)(i) = x(y(i))\). An \emph{inversion} of
\(x \in S_n\) is a pair \(i < j\) with \(x(i) > x(j)\). The Coxeter length
\(\ell(x)\) is the number of inversions of \(x\), or equivalently the minimum
number of factors in a generator expression for \(x\) (a \emph{reduced}
expression). In the \emph{Bruhat order} \(\le\) on \(S_n\), \(x \le y\) if and
only if some (equivalently, every) reduced expression for \(y\) contains a
reduced expression for \(x\) as a subword.

Let \(e \in S_n\) be the identity. Inside the complete flag variety
\(\mathcal{F}\) of \(\mathbb{C}^n\), for each \(y \in S_n\) let \(x_y\) be the
coordinate flag whose \(j\)-dimensional subspace is spanned by the standard
basis vectors with indices \(y(1),\ldots,y(j)\), and let
\(B \le \mathrm{GL}_n(\mathbb{C})\) be the subgroup of upper triangular
matrices. Setting
\(X_w = \overline{B \cdot x_w}\), we have \(x_y \in X_w\) if and only if
\(y \le w\).

For \(y \le w\), the Kazhdan--Lusztig polynomial \(P_{y,w}(q)\) is the local
intersection cohomology Poincar\'e polynomial of \(X_w\) at \(x_y\), where the
intersection cohomology complex is graded so that smooth points have stalk
cohomology in degree \(0\) (shifted by \([-\dim X_w]\) from the perverse
normalization), \(q^i\) records cohomological degree \(2i\), and the odd-degree
groups vanish \cite{KazhdanLusztig80}. Put \(P_w(q) = P_{e,w}(q)\) and
\(F(w) = P_w(1)\), with \(P_e(q) = 1\) in \(S_0\). Each \(P_{y,w}(q)\) has
constant term \(1\) and nonnegative integer coefficients, and satisfies
\(\deg P_{y,w} \le (\ell(w) - \ell(y) - 1)/2\) for \(y < w\)
\cite{KazhdanLusztig79,KazhdanLusztig80}. Write \([q^j]f(q)\) for the
coefficient of \(q^j\) in \(f(q)\) and \([q]f(q) = [q^1]f(q)\). For each
positive integer \(m\), define
\[
  \KL_m = \{w : F(w) \le m\}
  \qquad\text{and}\qquad
  B_m = \{w : F(w) > m \text{ and } F(u) \le m \text{ for all } u \prec w\}.
\]
By Billey and Braden's pattern monotonicity theorem
\cite[Theorem~1 and \S3.1]{BilleyBraden}, \(u \preceq w\) implies
\(F(u) \le F(w)\). Hence \(\KL_m \subseteq \Av(B_m)\); conversely, if
\(F(w) > m\), choosing a pattern \(u \preceq w\) of minimum size with
\(F(u) > m\) gives \(u \in B_m\), so \(\Av(B_m) \subseteq \KL_m\). Thus
\(\KL_m = \Av(B_m)\), and \(B_m\) is the pattern basis of \(\KL_m\).

In type \(A\), smoothness of \(X_w\) coincides with rational smoothness
\cite{Deodhar} and is characterized by \(F(w) = 1\): smooth Schubert
varieties satisfy \(P_w(q) = 1\) \cite{KazhdanLusztig80}, whereas whenever
\(X_w\) is singular, \(w\) contains \(\pat{3412}\) or \(\pat{4231}\) by
Lakshmibai and Sandhya's criterion \cite{LakshmibaiSandhya}, and both patterns
satisfy \(F = 2\). Hence
\(B_1 = \{\pat{3412},\pat{4231}\}\). Billey and Weed computed the
\(66\)-element basis \(B_2\) and asked whether \(B_m\) is finite for every
\(m \ge 1\) \cite[Theorem~A.1 and Appendix~A, Question~(1)]{Woo}. Our main
theorem answers this question affirmatively.

\begin{theorem}\label{thm:main}
For every positive integer \(m\), the basis \(B_m\) is finite. In particular,
\(P_{e,w}(1) \le m\) if and only if \(w\) avoids the finite set \(B_m\).
\end{theorem}

\subsection{Key concepts and outline of the proof}

A key tool in the proof of Theorem~\ref{thm:main} is the plateau quotient of
Lapid and Shusterman \cite[\S5.4]{LapidShusterman}, which we call the
descending core.

\begin{definition}\label{def:core}
A \emph{decreasing interval} of \(w \in S_n\) is a nonempty set of consecutive
positions \(p,p+1,\ldots,p+a-1\) with \(w(p+j) = w(p) - j\) for
\(0 \le j < a\). The maximal decreasing intervals partition \(\{1,\ldots,n\}\).
Contracting each maximal decreasing interval to a single entry and
standardizing yields the \emph{descending core} \(\rho(w)\); equivalently,
\(\rho(w) = w|U\) for any subset \(U\) selecting one position from each
maximal decreasing interval.

Conversely, write \(\delta_a = a\,(a-1)\cdots 1\) for \(a \ge 1\). Given
\(v \in S_k\) and positive integers \(a_1,\ldots,a_k\), the \emph{descending
inflation} \(v[\delta_{a_1},\ldots,\delta_{a_k}]\) replaces each position
\(i\) of \(v\) with a decreasing interval of length \(a_i\), placed in position
order \(1,\ldots,k\), so that the values for \(i\) are all smaller than those
for \(j\) whenever \(v(i) < v(j)\).
\end{definition}

For example, the maximal decreasing intervals of \(w = \pat{985437621}\)
partition its entries into the four blocks \(\pat{98}\), \(\pat{543}\),
\(\pat{76}\), and \(\pat{21}\); reading their value ranks in position order
gives \(\rho(w) = \pat{4231}\) (so \(|\rho(w)| = 4\)) and
\(w = \pat{4231}[\delta_2,\delta_3,\delta_2,\delta_2]\).

Every \(w\) admits a unique representation
\(w = \rho(w)[\delta_{a_1},\ldots,\delta_{a_k}]\), where \(k = |\rho(w)|\)
and \(a_1,\ldots,a_k\) are the lengths of its maximal decreasing intervals. An \emph{adjacent descent
by one} in \(v\) is a pair \(i, i+1\) with \(v(i) = v(i+1) + 1\). In
particular, \(\rho(w)\) has no adjacent descent by one, since two adjacent
blocks whose ranks were consecutive and decreasing would coalesce in \(w\).

\begin{definition}\label{def:graphs}
For a permutation \(v \in S_k\):
\begin{enumerate}
\item The \emph{inversion graph} \(G_v\) is the undirected graph on
      \(\{1,\ldots,k\}\) joining \(i < j\) whenever \((i,j)\) is an inversion
      of \(v\).
\item The \emph{strict inversion order} \(<_v\) on \(\{1,\ldots,k\}\) is given
      by \(i <_v j\) if \(i < j\) and \(v(i) > v(j)\), so \(G_v\) is its
      comparability graph. A relation \(i <_v j\) is a \emph{cover} if no
      \(k'\) satisfies \(i <_v k' <_v j\). The \emph{Hasse diagram}
      \(\Gamma_v\) is the directed graph on \(\{1,\ldots,k\}\) with edges
      \(i \to j\) for covers; its minimal and maximal elements under \(<_v\) are
      its \emph{sources} (no incoming edges) and \emph{sinks} (no outgoing
      edges).
\item For a graph \(H\) (directed or undirected), write \(V(H)\) and \(E(H)\)
      for its vertex and edge sets, \(H - x\) for the graph obtained by
      deleting vertex \(x\) and its incident edges, and \(c(H)\) for its number
      of connected components (ignoring edge directions). An undirected graph
      \(H\) has a \emph{cut vertex} \(x\) if \(c(H-x) > c(H)\), and is
      \emph{\(2\)-connected} if it is connected, has at least three vertices,
      and has no cut vertex. The \emph{cycle rank} of \(H\) is
      \(\beta(H) = |E(H)| - |V(H)| + c(H)\).
\end{enumerate}
\end{definition}

A \emph{chain} in a poset is a set of pairwise comparable elements.
Figure~\ref{fig:graphs} contrasts \(G_v\) and \(\Gamma_v\) for \(v \in S_9\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.49cm,y=.41cm]
  \foreach \offset/\title in {0/{\(G_v\)},12/{\(\Gamma_v\)}} {
    \begin{scope}[shift={(\offset,0)}]
      \permutationaxes{9}{1,...,9}
      \foreach \i/\j in {1/4,2/2,3/8,4/3,5/6,6/1,7/9,8/5,9/7} \coordinate (v\i) at (\i,\j);
      \ifnum\offset=0
        \foreach \a/\b in {1/2,1/4,1/6,2/6,3/4,3/5,3/6,3/8,3/9,4/6,5/6,5/8,7/8,7/9}
          \draw[fig edge,figblue] (v\a)--(v\b);
      \else
        \foreach \a/\b in {1/2,1/4,2/6,3/4,3/5,3/9,4/6,5/6,5/8,7/8,7/9}
          \draw[fig arrow,figblue,shorten >=2pt,shorten <=1pt] (v\a)--(v\b);
      \fi
      \foreach \i in {1,...,9} \fill (v\i) circle[radius=1.4pt];
      \node[fig label] at (5,10) {\title};
    \end{scope}
  }
\end{tikzpicture}
\caption{For \(v=\pat{428361957}\), each point is at \((i,v(i))\).
The inversion \((1,6)\) gives an edge of \(G_v\). Since \(1<_v2<_v6\),
\(\Gamma_v\) contains \(1\to2\) and \(2\to6\), with no edge \(1\to6\).
The connected graph \(\Gamma_v\) has \(11\) edges and cycle rank \(3\).}
\label{fig:graphs}
\end{figure}

The proof proceeds by showing that \(|\rho(w)| \le 15m - 3\) for all
\(w \in B_m\). When \(|\rho(w)| \ge 3\) and \(G_{\rho(w)}\) is not
\(2\)-connected, Section~\ref{sec:product} proves a Kazhdan--Lusztig product
formula for a partition separated by a decreasing subsequence (with an
alternative geometric proof of its Hecke-algebra core, Lemma~\ref{lem:hecke},
in Appendix~\ref{sec:geometric-appendix}), and Section~\ref{sec:cut} constructs
such a partition from a component or cut-vertex split, enabling
Section~\ref{sec:finiteness} to bound \(|\rho(w)|\) by induction on \(m\). When
\(G_{\rho(w)}\) is \(2\)-connected, Section~\ref{sec:linear} identifies
\([q]P_u(q)\) with \(\beta(\Gamma_u)\), bounds \(\beta(\Gamma_{\rho(w)})\) by
averaging over one-position deletions, and rules out two local configurations
in \(\Gamma_{\rho(w)}\); Section~\ref{sec:core-bound} then deduces
\(|\rho(w)| \le 15m - 3\) from the interval structure of sources and sinks and
two auxiliary posets. Finally, Section~\ref{sec:finiteness} combines both cases
and observes that for each fixed core, the block-length vectors of elements in
\(B_m\) form an antichain under coordinatewise comparison, so Dickson's lemma
\cite{Dickson} completes the proof of Theorem~\ref{thm:main}.
Section~\ref{sec:remarks} closes with remarks on effectivity, sharpness of the
core bound, and other Weyl groups.

\subsection*{Note on the use of AI}
Almost all of the proofs and exposition in this paper were produced by AI
systems (GPT-6.2 Sol and Gemini 4 Neon). The author's role was limited to
reading and understanding the
arguments and revising the paper to improve its clarity and presentation, and
the author takes responsibility for the correctness of the work.

\section{A product formula for a shared decreasing subsequence}\label{sec:product}

\subsection{A product formula in the Hecke algebra}

Fix \(n \ge 1\) and put \(S = \{s_i : 1 \le i < n\}\). For \(x \in S_n\), the
\emph{left} and \emph{right descent sets} are
\(D_L(x) = \{s \in S : \ell(sx) < \ell(x)\}\) and
\(D_R(x) = \{s \in S : \ell(xs) < \ell(x)\}\). Since multiplying on the right
(respectively, left) by \(s_i\) swaps positions (respectively, values) \(i\)
and \(i+1\),
\[
  s_i \in D_R(x) \iff x(i) > x(i+1),
  \qquad
  s_i \in D_L(x) \iff x^{-1}(i) > x^{-1}(i+1).
\]
For \(K \subseteq S\), let \(W_K = \langle K \rangle\) be the standard
parabolic subgroup generated by \(K\), and let \(w_K\) be its unique longest
element; then \(D_L(w_K) = D_R(w_K) = K\).

Let \(t\) be an indeterminate with \(q = t^2\). The Hecke algebra \(\mathcal{H}\)
of \(S_n\) over \(\Z[t,t^{-1}]\) is the free module with basis
\(\{T_x : x \in S_n\}\) and relations
\[
  T_s^2 = (q-1)T_s + qT_e \quad (s \in S),
  \qquad
  T_x T_y = T_{xy} \quad (x,y \in S_n,\ \ell(xy) = \ell(x) + \ell(y)).
\]
Put \(\widetilde{T}_x = t^{-\ell(x)}T_x\). The \emph{bar involution}
\(a \mapsto \overline{a}\) is the ring involution sending \(t \mapsto t^{-1}\)
and \(T_x \mapsto (T_{x^{-1}})^{-1}\). The Kazhdan--Lusztig basis
\(\{C'_y : y \in S_n\}\) is uniquely determined by \(\overline{C'_y} = C'_y\)
and
\[
  C'_y = \sum_{x \le y} h_{x,y}\widetilde{T}_x,
  \qquad h_{y,y} = 1,
  \qquad h_{x,y} \in t^{-1}\Z[t^{-1}] \text{ for } x < y,
\]
where \(h_{x,y} = t^{\ell(x)-\ell(y)} P_{x,y}(q)\) for \(x \le y\)
\cite{KazhdanLusztig79,KazhdanLusztig80}.

For \(K \subseteq S\), every reduced expression for \(y \in W_K\) uses only
generators in \(K\), so \((W_K,K)\) inherits the length function and Bruhat
order from \(S_n\), and \([e,y] \subseteq W_K\). The submodule
\(\mathcal{H}_K = \bigoplus_{x \in W_K} \Z[t,t^{-1}] T_x\) is a subalgebra
isomorphic to the Hecke algebra of \((W_K,K)\) and is closed under the bar
involution because
\(\overline{T_s} = T_s^{-1} = q^{-1}T_s - (1 - q^{-1})T_e \in \mathcal{H}_K\)
for \(s \in K\). Hence \(C'_y\) for \(y \in W_K\) is computed within
\(\mathcal{H}_K\), so \(P_{x,y}(q)\) is invariant under Coxeter isomorphisms
\((W_K,K) \xrightarrow{\sim} (W'_{K'},K')\).

\begin{lemma}\label{lem:hecke}
Let \(I, J \subseteq S\) be subsets of standard generators, and put
\(K = I \cap J\). Suppose that \(u \in W_I\) satisfies \(K \subseteq D_L(u)\)
and \(v \in W_J\) satisfies \(K \subseteq D_R(v)\). Then
\[
  P_{v w_K u}(q) = P_v(q)P_u(q).
\]
\end{lemma}

\begin{proof}
For \(s \in K\), the lifting property gives \(sx \le u\) whenever \(x \le u\)
and \(xs \le v\) whenever \(x \le v\), since \(su < u\) and \(vs < v\)
\cite[\S\S2.2,~2.4]{BjornerBrenti}. Thus \([e,u]\) and \([e,v]\) are unions
of cosets \(W_K a\) and \(b W_K\), respectively, with \(a,b\) their
minimum-length representatives. Their coset maxima satisfy \(w_K a \le u\)
and \(b w_K \le v\). The cosets of \(u\) and \(v\) give \(u = w_K a_0\)
and \(v = b_0 w_K\).

By descent invariance \cite[Corollary~7.14]{Humphreys}, \(P_{x,u}(q)\) is
constant on each \(W_K a\), and \(P_{x,v}(q)\) on each \(b W_K\).
Applied to \(w_K\), this also gives \(P_{y,w_K}(q) = 1\) for \(y \in W_K\), so
\(C'_{w_K} = t^{-\ell(w_K)}\sum_{y \in W_K} T_y\).
The coefficient of \(T_x\) in \(C'_u\) is \(t^{-\ell(u)}P_{x,u}(q)\).
Grouping these coefficients by coset and using length additivity within
each coset gives
\[
  C'_u = \sum_a h_{w_K a,u}\, C'_{w_K}\widetilde{T}_a,
  \qquad
  C'_v = \sum_b h_{b w_K,v}\, \widetilde{T}_b C'_{w_K}.
\]

For \(s \in K\), the Hecke relation gives
\(T_s(T_y + T_{sy}) = q(T_y + T_{sy})\) whenever \(\ell(sy) > \ell(y)\).
Summing over the pairs \(\{y,sy\}\) in \(W_K\) gives
\(T_s C'_{w_K} = q C'_{w_K}\), hence
\(T_y C'_{w_K} = q^{\ell(y)} C'_{w_K}\) for \(y \in W_K\). Thus
\[
  (C'_{w_K})^2 = \kappa_K C'_{w_K},
  \qquad
  \kappa_K = t^{-\ell(w_K)} \sum_{y \in W_K} q^{\ell(y)}.
\]
Multiplying the coset expansions now gives \(C'_v C'_u = \kappa_K \mathcal D\), where
\[
  \mathcal{D} = \sum_{b,a} h_{b w_K, v}\, h_{w_K a, u}\,
                \widetilde{T}_b C'_{w_K} \widetilde{T}_a,
\]
which is bar invariant. Indeed, the square identity for the bar-invariant
\(C'_{w_K}\) gives \(\overline{\kappa_K} = \kappa_K\), and the product identity
then gives \(\overline{\mathcal D} = \mathcal D\) by cancellation in the free
\(\Z[t,t^{-1}]\)-module \(\mathcal H\).

Since \(b \in W_J\) has \(D_R(b) \subseteq J\) and \(D_R(b) \cap K = \varnothing\),
we have \(D_R(b) \cap I = \varnothing\), so \(b\) is the minimum-length
representative of \(b W_I\). For \(y \in W_K\) and \(a \in W_I\) with
\(D_L(a) \cap K = \varnothing\), we have \(y a \in W_I\) with
\(\ell(ya) = \ell(y) + \ell(a)\), hence
\(\ell(bya) = \ell(b) + \ell(y) + \ell(a)\) and
\(\widetilde{T}_b \widetilde{T}_y \widetilde{T}_a = \widetilde{T}_{bya}\).
Moreover, \(x = b y a\) uniquely determines \((b,y,a)\): \(b\) is the
minimum-length representative of \(x W_I\), \(a\) is that of
\(W_K(b^{-1}x)\), and \(y = (ya)a^{-1}\). Because passing to minimum-length
coset representatives preserves the Bruhat order \cite[Proposition~2.5.1]{BjornerBrenti},
\(w_K a \le w_K a_0\) and \(b w_K \le b_0 w_K\) imply \(a \le a_0\) and
\(b \le b_0\). Combining reduced subwords for \(b \le b_0\), \(y \le w_K\), and
\(a \le a_0\) gives \(b y a \le b_0 w_K a_0\). Note also that \(w_K^2 = e\),
so \(b_0 w_K a_0 = (b_0 w_K) w_K (w_K a_0) = v w_K u\) with
\(\ell(v w_K u) = \ell(b_0) + \ell(w_K) + \ell(a_0) = \ell(v) + \ell(u) - \ell(w_K)\).

Expanding \(\mathcal{D}\) yields
\[
  \mathcal{D} = \sum_{b,y,a}
    h_{b w_K, v}\, h_{w_K a, u}\, t^{\ell(y)-\ell(w_K)}\, \widetilde{T}_{bya},
\]
with distinct triples \((b,y,a)\) indexing distinct elements
\(\widetilde{T}_{bya}\). The triple \((b_0, w_K, a_0)\) contributes \(1\) to
\(\widetilde{T}_{v w_K u}\), while every other triple has \(b < b_0\),
\(y < w_K\), or \(a < a_0\) and therefore contributes a coefficient in
\(t^{-1}\Z[t^{-1}]\). By uniqueness of the Kazhdan--Lusztig basis,
\(\mathcal{D} = C'_{v w_K u}\).

Finally, by length additivity, \(b y a = e\) only when \(b = y = a = e\).
Using descent invariance to get \(P_{w_K,v}(q) = P_v(q)\) and
\(P_{w_K,u}(q) = P_u(q)\), the coefficient of \(\widetilde{T}_e\) in
\(\mathcal{D}\) is
\[
  h_{w_K,v}\, h_{w_K,u}\, t^{-\ell(w_K)}
  = t^{\ell(w_K)-\ell(v)-\ell(u)} P_v(q)P_u(q)
  = t^{-\ell(v w_K u)} P_v(q)P_u(q).
\]
Comparing with \(h_{e, v w_K u} = t^{-\ell(v w_K u)} P_{v w_K u}(q)\) yields
\(P_{v w_K u}(q) = P_v(q)P_u(q)\).
\end{proof}

Taking \(K = S\) in the argument for \(w_K\) above gives
\(P_{\delta_n}(q) = P_{w_S}(q) = 1\) for every decreasing permutation
\(\delta_n\). Appendix~\ref{sec:geometric-appendix} gives a geometric proof of
Lemma~\ref{lem:hecke}.

\begin{remark}\label{rem:hecke-general}
The proof of Lemma~\ref{lem:hecke} uses only Coxeter-group and Hecke-algebra
properties, so it holds verbatim in any Coxeter group \((W,S)\) whenever
\(K = I \cap J\) generates a finite parabolic subgroup \(W_K\). Moreover,
since \(P_{x,vw_Ku}(0) = 1 \ne 0\) for all \(x \le v w_K u\), the identity
\(\mathcal{D} = C'_{vw_Ku}\) shows that every \(x \le v w_K u\) factors
uniquely as \(x = bya\), where \(y \in W_K\), \(b\) is the minimum-length
representative of \(bW_K \subseteq W_J\) with \(b w_K \le v\), and \(a\) is the
minimum-length representative of \(W_Ka \subseteq W_I\) with \(w_K a \le u\).
For these \(b,y,a\), we have
\[
  P_{bya,\,vw_Ku}(q) = P_{bw_K,v}(q)\,P_{w_Ka,u}(q).
\]
\end{remark}

\subsection{Factorization along a separating decreasing subsequence}

For sets of integers \(X, Y\), write \(X < Y\) if \(x < y\) for all \(x \in X\)
and \(y \in Y\). Let \(w \in S_n\). A partition \((A, Q, D)\) of
\(\{1,\ldots,n\}\) into three (possibly empty) subsets is a \emph{separating
partition} of \(w\) if:
\begin{enumerate}
\item \(A \cup Q < D\) (every position in \(A \cup Q\) precedes every
      position in \(D\));
\item \(w(A) < w(Q \cup D)\) (every value at \(A\) is smaller than every
      value at \(Q \cup D\));
\item \(w\) is decreasing on \(Q\) (that is, \(w(j_1) > w(j_2)\) whenever
      \(j_1 < j_2\) in \(Q\)).
\end{enumerate}
Positions in \(A\) and \(Q\) may interleave, as may values at \(Q\) and \(D\)
(Figure~\ref{fig:separator}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.59cm,y=.44cm]
  \permutationaxes{9}{1,...,9}
  \foreach \i/\j in {1/9,3/7,6/5}
    \fill[figred] (\i,\j) circle[radius=2.25pt];
  \foreach \i/\j in {2/2,4/3,5/1}
    \fill[figblue] (\i,\j) circle[radius=2.25pt];
  \foreach \i/\j in {7/8,8/6,9/4}
    \fill[figgreen] (\i,\j) circle[radius=2.25pt];
  \draw[figred,semithick,dashed] (1,9)--(3,7)--(6,5);
  \draw[gray,densely dotted] (6.5,.64)--(6.5,9.35);
  \draw[gray,densely dotted] (.65,3.5)--(9.34,3.5);
  \node[fig label,text=figblue,anchor=west] at (10,7.6) {\(A=\{2,4,5\}\)};
  \node[fig label,text=figred,anchor=west] at (10,6.2) {\(Q=\{1,3,6\}\)};
  \node[fig label,text=figgreen,anchor=west] at (10,4.8) {\(D=\{7,8,9\}\)};
\end{tikzpicture}
\caption{A separating partition of \(w=\pat{927315864}\). The dotted lines
separate \(A\cup Q\) from \(D\) in position and \(A\) from \(Q\cup D\) in
value; the dashed line joins the \(Q\)-points in position order.}
\label{fig:separator}
\end{figure}

\begin{lemma}\label{lem:separator}
Let \(w \in S_n\) admit a separating partition \((A, Q, D)\) satisfying
conditions~(1)--(3) above. Then for every subset \(U \subseteq \{1,\ldots,n\}\)
of positions of \(w\),
\[
  P_{w|U}(q) = P_{w|(U \cap (A \cup Q))}(q)\, P_{w|(U \cap (Q \cup D))}(q).
\]
\end{lemma}

\begin{proof}
Restricting \(w\) to \(U\) preserves the relative order of positions and values,
so \((U \cap A, U \cap Q, U \cap D)\) induces a separating partition of
\(w|U\); hence it suffices to treat \(U = \{1,\ldots,n\}\). If
\(A = \varnothing\), then \(w|(A \cup Q) = w|Q\) is decreasing (so
\(P_{w|Q}(q) = 1\)) and \(w|(Q \cup D) = w\), giving the identity;
symmetrically, it holds when \(D = \varnothing\). Assume \(A, D \ne \varnothing\)
and set \(a = |A| \ge 1\), \(h = |Q| \ge 0\). By~(1) and~(2),
\(A \cup Q = \{1,\ldots,a+h\}\) and \(w(Q \cup D) = \{a+1,\ldots,n\}\).

Let \(u \in S_n\) act as \(w|(A \cup Q)\) on \(\{1,\ldots,a+h\}\) and fix
\(\{a+h+1,\ldots,n\}\), so \(u \in W_I\) for \(I = \{s_1,\ldots,s_{a+h-1}\}\).
Let \(v \in S_n\) fix \(\{1,\ldots,a\}\) and act on \(\{a+1,\ldots,n\}\) as
\(w|(Q \cup D)\) shifted by \(+a\) in position and value, so \(v \in W_J\) for
\(J = \{s_{a+1},\ldots,s_{n-1}\}\). By Coxeter invariance,
\(P_u(q) = P_{w|(A \cup Q)}(q)\) and \(P_v(q) = P_{w|(Q \cup D)}(q)\).

The intersection \(K = I \cap J = \{s_{a+1},\ldots,s_{a+h-1}\}\) permutes
\(\{a+1,\ldots,a+h\}\) (with \(K = \varnothing\) and \(w_K = e\) if
\(h \le 1\)). By~(2) and~(3), the values \(a+1,\ldots,a+h\) appear in \(u\) at
\(Q\) in decreasing order, so \(K \subseteq D_L(u)\). By~(1) and~(3), the
first \(h\) active positions \(a+1,\ldots,a+h\) of \(v\) correspond to \(Q\)
and carry decreasing values, so \(K \subseteq D_R(v)\).

Finally, we check \(v w_K u(i) = w(i)\) for each \(i \in \{1,\ldots,n\}\):
\begin{itemize}
\item If \(i \in A\), then by~(1) and~(2) \(u(i) = w(i) \in \{1,\ldots,a\}\),
      which is fixed by both \(w_K\) and \(v\).
\item If \(i \in D\), then \(i > a + h\) is fixed by \(u\) and \(w_K\), and
      by~(1) and~(2) \(v(i)\) is \(a\) plus the rank of \(w(i)\) in
      \(Q \cup D\), namely \(w(i)\).
\item If \(i \in Q\) is the \(r\)-th element of \(Q\) from left to right
      (\(1 \le r \le h\)), then~(2) and~(3) give \(u(i) = a + h + 1 - r\),
      \(w_K\) reverses \(\{a+1,\ldots,a+h\}\) to give \(a + r\), and since
      \(Q < D\), \(a + r\) is the active position of \(v\) corresponding to
      \(i\), so \(v(a+r) = w(i)\) by~(1) and~(2).
\end{itemize}
Thus \(w = v w_K u\), and Lemma~\ref{lem:hecke} gives
\(P_w(q) = P_v(q)P_u(q)\).
\end{proof}

\section{Reduction at a cut vertex}\label{sec:cut}

For \(x \in S_n\) with \(n \ge 1\), define the \emph{reversal-complement}
\(x^* = \delta_n x \delta_n\), so \(x^*(i) = n + 1 - x(n + 1 - i)\) (and put
\(x^* = x\) in \(S_0\)). Since \(\delta_n s_i \delta_n = s_{n-i}\) for
\(1 \le i < n\), conjugation by \(\delta_n\) is a Coxeter automorphism of
\((S_n, S)\) fixing \(e\), so \(P_{x^*}(q) = P_x(q)\) by Coxeter invariance
from Section~\ref{sec:product}. For \(U \subseteq \{1,\ldots,n\}\), put
\(U^* = \{n+1-i : i \in U\}\). Reversal-complement sends maximal decreasing
intervals to maximal decreasing intervals, reverses \(<_x\), and satisfies
\((x|U)^* = x^*|U^*\) and \(\rho(x^*) = \rho(x)^*\).

\begin{lemma}\label{lem:cut}
Suppose \(w\) is a permutation with \(|\rho(w)| \ge 3\) such that \(G_{\rho(w)}\) is not \(2\)-connected. Then there
exist proper subsets \(U_1, U_2 \subsetneq \{1,\ldots,|w|\}\) with
\(U_1 \cup U_2 = \{1,\ldots,|w|\}\) such that:
\begin{enumerate}
\item For every subset \(U \subseteq \{1,\ldots,|w|\}\),
      \[
        P_{w|U}(q) = P_{w|(U \cap U_1)}(q)\, P_{w|(U \cap U_2)}(q).
      \]
\item With \(A = U_1 \setminus U_2\), \(Q = U_1 \cap U_2\), and \(D = U_2 \setminus U_1\),
      \(Q\) is either empty or a single maximal decreasing interval of \(w\),
      and \(A < D\) and \(w(A) < w(D)\).
\end{enumerate}
\end{lemma}

\begin{proof}
Set \(v = \rho(w)\) and \(k = |v| \ge 3\). We first note that for any
permutation \(\pi\), the connected components of \(G_\pi\) form contiguous
intervals of positions, ordered identically by position and by value. Indeed,
if a vertex \(z \notin K\) lay between \(i, j \in K\) in a component \(K\)
(\(i < z < j\)), then nonadjacency with \(z\) would force \(\pi(a) < \pi(z)\)
for all \(a \in K\) with \(a < z\) and \(\pi(z) < \pi(b)\) for all \(b \in K\)
with \(b > z\), disconnecting \(K\); absence of inter-component edges then
forces position and value order of components to agree.

If \(G_v\) is disconnected, split its components into two nonempty groups at a
boundary between consecutive components, and let \(U_1, U_2\) be the unions of
the corresponding maximal decreasing intervals of \(w\). Then
\((A, Q, D) = (U_1, \varnothing, U_2)\) satisfies \(A < D\) and
\(w(A) < w(D)\), so it is a separating partition of \(w\); this gives~(2), and
Lemma~\ref{lem:separator} gives~(1).

Suppose now that \(G_v\) is connected and has a cut vertex \(z\). Every
connected component of \(G_v - z\) (the inversion graph of
\(v|(\{1,\ldots,k\} \setminus \{z\})\)) contains a neighbor of \(z\). All
neighbors of \(z\) lie on the same side of \(z\) in \(<_v\): if \(z\) had both
a lower neighbor and an upper neighbor, transitivity would join them in
\(G_v - z\) and place all neighbors of \(z\) in one component.

If all neighbors of \(z\) lie below \(z\) in \(<_v\), apply the construction
below to \(w^*\) (whose cut vertex \(k+1-z\) has all neighbors above it) to
obtain \(U'_1, U'_2\) for \(w^*\), with \(A' = U'_1 \setminus U'_2\),
\(Q' = U'_1 \cap U'_2\), and \(D' = U'_2 \setminus U'_1\), and put
\(U_1 = (U'_2)^*\) and \(U_2 = (U'_1)^*\). Then~(1) follows from
\(P_{x^*}(q) = P_x(q)\) and \((w|U)^* = w^*|U^*\). Moreover,
\(A = (D')^*\), \(Q = (Q')^*\), and \(D = (A')^*\), so reversal-complement
sends \(Q'\) to a maximal decreasing interval \(Q\) of \(w\) and turns
\(A' < D'\) and \(w^*(A') < w^*(D')\) into \(A < D\) and \(w(A) < w(D)\),
giving~(2). Thus we may assume \(z <_v j\) for every neighbor \(j\) of \(z\).

Partition the connected components of \(G_v - z\) by position order into
nonempty initial and terminal groups \(A_0\) and \(D_0\). By the interval
property for \(G_v - z\), \(A_0 < D_0\) and \(v(A_0) < v(D_0)\). Choose
neighbors \(a_0 \in A_0\) and \(d_0 \in D_0\) of \(z\); since \(z <_v a_0\)
and \(z <_v d_0\),
\[
  z < a_0 < D_0
  \qquad\text{and}\qquad
  v(A_0) < v(d_0) < v(z).
\]
Hence \(A_0 \cup \{z\} < D_0\) and \(v(A_0) < v(\{z\} \cup D_0)\).
Figure~\ref{fig:cut} illustrates this configuration.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.58cm,y=.46cm]
  \permutationaxes{9}{1,...,9}
  \draw[gray,densely dotted] (5.5,.64)--(5.5,9.35);
  \draw[gray,densely dotted] (.65,4.5)--(9.34,4.5);
  \draw[figblue,rounded corners,fill=figblue!9,fill opacity=.6]
    (.65,.65) rectangle (5.35,4.35);
  \draw[figgreen,rounded corners,fill=figgreen!9,fill opacity=.6]
    (5.65,4.65) rectangle (9.35,9.35);
  \foreach \i/\j in {1/2,2/4,3/1,4/7,5/3,6/6,7/9,8/5,9/8}
    \coordinate (v\i) at (\i,\j);
  \foreach \a/\b in {1/3,2/3,2/5,6/8,7/8,7/9}
    \draw[gray,fig edge] (v\a)--(v\b);
  \draw[figred,fig edge] (v4)--(v5) (v4)--(v6);
  \foreach \i in {1,2,3,5,6,7,8,9} \fill (v\i) circle[radius=1.65pt];
  \fill[figred] (v4) circle[radius=2.25pt];
  \node[anchor=south,text=figred] at (4,7.15) {\(z\)};
  \node[anchor=north] at (5,2.85) {\(a_0\)};
  \node[anchor=south west] at (6.05,6.05) {\(d_0\)};
  \node[fig label,text=figblue] at (2.2,4.95) {\(A_0\)};
  \node[fig label,text=figgreen] at (8.7,9.8) {\(D_0\)};
\end{tikzpicture}
\caption{For \(v=\pat{241736958}\) and \(z=4\), the boxes mark the two
connected components \(A_0=\{1,2,3,5\}\) and \(D_0=\{6,7,8,9\}\) of \(G_v-z\),
separated by the dotted lines in position and value. The red edges join \(z\) to
\(a_0=5\) and \(d_0=6\); the remaining edge from \(z\) to \(8\) is omitted.}
\label{fig:cut}
\end{figure}

Let \(A, Q, D\) be the unions of the maximal decreasing intervals of \(w\)
corresponding to \(A_0, \{z\}, D_0\). Since \(Q\) is decreasing and the above
inequalities lift from \(v\) to \(w\), \((A, Q, D)\) is a separating
partition of \(w\) with \(A < D\) and \(w(A) < w(D)\). Putting
\(U_1 = A \cup Q\) and \(U_2 = Q \cup D\) establishes~(2), and
Lemma~\ref{lem:separator} gives~(1).
\end{proof}

\section{The linear coefficient and local constraints on the core}\label{sec:linear}

For \(w \in B_m\), put \(v = \rho(w)\). We use the formula below to bound
\(\beta(\Gamma_v)\) by averaging over one-position deletions, then establish
two local constraints on \(v\).

\begin{lemma}\label{lem:coefficient}
For every permutation \(w\),
\[
  [q]P_w(q) = \beta(\Gamma_w).
\]
\end{lemma}

\begin{proof}
For the empty permutation both sides are zero. Otherwise, Dyer's formula
expresses \([q]P_w(q)\) as the number of coatoms minus the number of atoms of
the Bruhat interval \([e,w]\) \cite[Lemma~7.28(ii)]{Dyer}.
Tagawa identifies these counts with \(|E(\Gamma_w)|\) and
\(|V(\Gamma_w)| - c(\Gamma_w)\), respectively \cite[Proposition~1.7]{Tagawa}.
Their difference is \(\beta(\Gamma_w)\).
\end{proof}

Since \(P_u(q)\) has constant term \(1\) and nonnegative integer
coefficients, Lemma~\ref{lem:coefficient} gives
\(\beta(\Gamma_u) = [q]P_u(q) \le F(u) - 1\) for every permutation \(u\) (and
hence \(\beta(\Gamma_u) \le m - 1\) whenever \(u \prec w \in B_m\)).

\begin{lemma}\label{lem:average}
Suppose \(w \in B_m\), \(v = \rho(w)\), \(G_v\) is connected, and \(|v| > 2m\). Then
\[
  \beta(\Gamma_v) \le m.
\]
\end{lemma}

\begin{proof}
If \(v \prec w\), then \(\beta(\Gamma_v) \le F(v) - 1 \le m - 1 < m\). Assume
therefore that \(v = w\), and set \(n = |v| > 2m\) and \(b = \beta(\Gamma_v)\).
Since \(G_v\) is connected, \(\Gamma_v\) is connected and
\(|E(\Gamma_v)| = n - 1 + b\).

For each \(i \in \{1,\ldots,n\}\), let
\(u_i = v|(\{1,\ldots,n\} \setminus \{i\})\). Deleting \(i\)
preserves \(<_v\) on the remaining positions, so every edge of \(\Gamma_v\)
not incident to \(i\) yields a distinct edge of \(\Gamma_{u_i}\).
Because \(u_i \prec w\), we have
\(\beta(\Gamma_{u_i}) \le m - 1\); as
\(c(\Gamma_{u_i}) \ge 1\), it follows that
\[
  |E(\Gamma_{u_i})|
  = \beta(\Gamma_{u_i}) + (n - 1) - c(\Gamma_{u_i})
  \le n + m - 3.
\]
Each edge of \(\Gamma_v\) survives in \(n - 2\) of the \(n\) deletions.
Summing over \(i = 1,\ldots,n\) gives
\((n - 2)(n - 1 + b) \le n(n + m - 3)\), or
\((n - 2)b \le (n - 2)m + 2(m - 1)\). Since \(n > 2m \ge 2\), we have
\(n - 2 > 2(m - 1) \ge 0\), so \(b < m + 1\), and hence \(b \le m\).
\end{proof}

\begin{lemma}\label{lem:local}
Let \(w \in B_m\) and set \(v = \rho(w)\). Then:
\begin{enumerate}
\item No edge \(x \to y\) of \(\Gamma_v\) joins a vertex \(x\) of out-degree
      \(1\) to a vertex \(y\) of in-degree \(1\).
\item For every source or sink of \(\Gamma_v\), the values of \(v\) at its
      neighbors in \(G_v\) do not form a decreasing subsequence of \(v\).
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), we use only that \(v\) has no adjacent descent by one. Suppose an edge \(x \to y\) of \(\Gamma_v\) is the unique outgoing
edge at \(x\) and the unique incoming edge at \(y\). Any \(z \ne x\) with
\(z <_v y\) has a directed path to \(y\) ending with \(x \to y\), forcing
\(z <_v x\) (so \(z < x\) and \(v(z) > v(x)\)). Symmetrically, any \(z \ne y\)
with \(x <_v z\) has a directed path from \(x\) starting with \(x \to y\),
forcing \(y <_v z\) (so \(z > y\) and \(v(z) < v(y)\)). If \(x < z < y\), then
\(v(y) < v(x)\) implies \(v(z) > v(y)\) or \(v(z) < v(x)\), giving either
\(z <_v y\) (so \(z < x\)) or \(x <_v z\) (so \(z > y\)), a contradiction; thus
\(y = x + 1\). Likewise, if \(v(y) < v(z) < v(x)\), then \(x < y\) implies
\(z < y\) or \(z > x\), giving either \(z <_v y\) (so \(v(z) > v(x)\)) or
\(x <_v z\) (so \(v(z) < v(y)\)), a contradiction; thus \(v(x) = v(y) + 1\).
Hence \((x,y)\) is an adjacent descent by one in \(v\), contradicting
\(v = \rho(w)\).

For~(2), suppose a source or sink \(x\) of \(\Gamma_v\) has neighbors in
\(G_v\) whose values decrease in position order. Because reversal-complement
preserves pattern containment and \(F\) (hence \(B_m\)), exchanges sources and
sinks, and preserves decreasing subsequences, we may assume \(x\) is a sink.
Let \(M\) be the maximal decreasing interval of \(w\) for \(x\), and \(Q\)
the union of the maximal decreasing intervals for the neighbors of \(x\) in
\(G_v\). Since \(x\) is a sink, every neighbor \(y\) of \(x\) satisfies
\(y <_v x\), so \(Q < M\), \(w(M) < w(Q)\), and \(w\) is decreasing on \(Q\).
All positions outside \(M \cup Q\) correspond to vertices incomparable with
\(x\) in \(<_v\) and therefore partition into \(A\) (positions preceding \(M\)
with values below \(w(M)\)) and \(D\) (positions following \(M\) with values
above \(w(M)\)), satisfying \(A < M < D\) and \(w(A) < w(M) < w(D)\)
(Figure~\ref{fig:remove-sink}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.59cm,y=.44cm]
  \permutationaxes{9}{1,...,9}
  \draw[figred,dashed] (1,9)--(3,7)--(5,6)--(6,4)--(7,3);
  \foreach \i/\j in {1/9,3/7,5/6}
    \fill[figred] (\i,\j) circle[radius=2.2pt];
  \foreach \i/\j in {2/2,4/1}
    \fill[figblue] (\i,\j) circle[radius=2.2pt];
  \foreach \i/\j in {8/8,9/5}
    \fill[figgreen] (\i,\j) circle[radius=2.2pt];
  \foreach \i/\j in {6/4,7/3}
    \draw[figred,thick,fill=white] (\i,\j) circle[radius=2.2pt];
  \node[fig label,text=figblue,anchor=west] at (10,8) {\(A=\{2,4\}\)};
  \node[fig label,text=figred,anchor=west] at (10,6.65) {\(Q=\{1,3,5\}\)};
  \node[fig label,text=figred,anchor=west] at (10,5.3) {\(M=\{6,7\}\)};
  \node[fig label,text=figgreen,anchor=west] at (10,3.95) {\(D=\{8,9\}\)};
\end{tikzpicture}
\caption{In \(w=\pat{927164385}\), the open circles mark \(M\).
The dashed line joins \(Q\cup M\) in position order. Since
\(w|(Q\cup M)\) is decreasing, its factor in \(P_w(q)\) is \(1\).}
\label{fig:remove-sink}
\end{figure}

Thus \(A \cup Q < M \cup D\) and \(w(A) < w(Q \cup M \cup D)\), so
\((A, Q, M \cup D)\) is a separating partition of \(w\). Applying
Lemma~\ref{lem:separator} to \(w\) and to \(U = A \cup Q \cup D\) gives
\[
  P_w(q) = P_{w|(A \cup Q)}(q)\, P_{w|(Q \cup M \cup D)}(q),
  \qquad
  P_{w|(A \cup Q \cup D)}(q) = P_{w|(A \cup Q)}(q)\, P_{w|(Q \cup D)}(q).
\]
Likewise, after standardizing \(Q \cup M \cup D\), the inequalities
\(M \cup Q < D\) and \(w(M) < w(Q \cup D)\) show that \((M, Q, D)\) induces a
separating partition of \(w|(Q \cup M \cup D)\), so Lemma~\ref{lem:separator}
gives
\(P_{w|(Q \cup M \cup D)}(q) = P_{w|(M \cup Q)}(q)\, P_{w|(Q \cup D)}(q)\).
Because \(Q < M\), \(w(M) < w(Q)\), and both \(Q\) and \(M\) are decreasing,
\(w|(M \cup Q)\) is decreasing, so \(P_{w|(M \cup Q)}(q) = 1\). Consequently
\(P_w(q) = P_{w|(A \cup Q \cup D)}(q)\), giving
\(F(w|(A \cup Q \cup D)) = F(w) > m\), which contradicts \(w \in B_m\) since
\(M \ne \varnothing\) implies \(w|(A \cup Q \cup D) \prec w\).
\end{proof}

\section{Bounding a 2-connected descending core}\label{sec:core-bound}

In this section we prove \(|\rho(w)| \le 15m - 3\) whenever \(w \in B_m\),
\(|\rho(w)| \ge 3\), and \(G_{\rho(w)}\) is \(2\)-connected.

Fix \(v \in S_n\) with \(n \ge 3\), put \(P = \{1,\ldots,n\}\), and let
\(\mathcal{P} = (P, <_v)\) be its strict inversion order with Hasse diagram
\(\Gamma = \Gamma_v\). Write \(p \le_v q\) if \(p = q\) or \(p <_v q\).
Let \(S \subseteq P\) and \(T \subseteq P\) be the sets
of sources (minimal elements of \(<_v\)) and sinks (maximal elements of
\(<_v\)), respectively, and write \(d^+(u) = d^+_\Gamma(u)\) and
\(d^-(u) = d^-_\Gamma(u)\) for the out- and in-degrees in \(\Gamma\). For
\(Y \subseteq P\), standardization identifies the induced subposet
\(\mathcal{P}|Y\) with the strict inversion order of \(v|Y\), so
\(\Gamma_{v|Y}\) is the Hasse diagram of \(\mathcal{P}|Y\). For \(u \in P\),
set
\[
  U^+(u) = \{y \in P : u <_v y\}
  \qquad\text{and}\qquad
  T(u) = \{t \in T : u \le_v t\}.
\]
For \(x \in S\), \(U^+(x)\) is the neighborhood of \(x\) in \(G_v\), and two
elements \(i < j\) in \(U^+(x)\) satisfy \(i <_v j\) if and only if
\(v(i) > v(j)\); hence \(\{z \in P : z \ge_v x\} = \{x\} \cup U^+(x)\) is a
chain in \(\mathcal{P}\) precisely when the values of \(v\) at the neighbors
of \(x\) in \(G_v\) decrease in position order. Dually, for \(t \in T\),
\(\{z \in P : z \le_v t\}\) is a chain precisely when the values of \(v\) at
the neighbors of \(t\) in \(G_v\) decrease in position order.

\begin{lemma}\label{lem:intervals}
Let \(v \in S_n\) with \(n \ge 3\) and suppose that \(G_v\) is connected. Then
\(S\) and \(T\) are disjoint and nonempty. Writing
\(S = \{x_1 < x_2 < \cdots < x_s\}\) in position order:
\begin{enumerate}
\item \(v(x_1) < v(x_2) < \cdots < v(x_s)\).
\item For every \(p \in P\), the set
      \(I(p) = \{i \in \{1,\ldots,s\} : x_i \le_v p\}\) is a nonempty contiguous
      interval \([L(p), R(p)] \subseteq \{1,\ldots,s\}\), and \(p \le_v q\)
      implies \(I(p) \subseteq I(q)\).
\item For each \(r \in \{1,\ldots,s-1\}\), put
      \(g_r = |\{t \in T : \{r, r+1\} \subseteq I(t)\}|\). Then \(g_r \ge 1\).
\item \(\displaystyle |\{(x,t) \in S \times T : x <_v t\}|
      = \sum_{t \in T} |I(t)| = |T| + \sum_{r=1}^{s-1} g_r\).
\end{enumerate}
\end{lemma}

\begin{proof}
Since \(G_v\) is connected and \(n \ge 3\), no vertex is isolated, so
\(S \cap T = \varnothing\) and \(S, T \ne \varnothing\). For~(1), if \(i < j\),
then \(x_i < x_j\) and minimality of \(x_j\) prevents \(x_i <_v x_j\), forcing
\(v(x_i) < v(x_j)\).

For~(2), following incoming edges of \(\Gamma\) backwards from \(p\) reaches
some \(x_i \le_v p\), so \(I(p) \ne \varnothing\). If \(p = x_r \in S\), then
\(I(p) = \{r\}\) because \(S\) is an antichain. If \(p \notin S\), then
\(i \in I(p)\) if and only if \(x_i < p\) and \(v(x_i) > v(p)\); by~(1), these
two inequalities cut out an initial interval \(\{1,\ldots,R(p)\}\) and a
terminal interval \(\{L(p),\ldots,s\}\), so \(I(p) = [L(p), R(p)]\) is
contiguous. Transitivity of \(\le_v\) gives
\(p \le_v q \implies I(p) \subseteq I(q)\).

For~(3), if \(g_r = 0\) for some \(r\), then every \(p \in P\) lies below some
\(t \in T\) and satisfies \(I(p) \subseteq I(t) \nsupseteq \{r, r+1\}\), so
either \(R(p) \le r\) or \(L(p) \ge r+1\). Thus
\(P_1 = \{p : R(p) \le r\}\) (containing \(x_1\)) and
\(P_2 = \{p : L(p) \ge r+1\}\) (containing \(x_s\)) partition \(P\) into two
nonempty sets, and \(p <_v q \implies I(p) \subseteq I(q)\) prevents any edge
of \(G_v\) between \(P_1\) and \(P_2\), contradicting connectedness of \(G_v\).

For~(4), since \(S \cap T = \varnothing\), \((x_i, t) \in S \times T\)
satisfies \(x_i <_v t\) if and only if \(i \in I(t)\). Counting by \(t \in T\)
and writing \(|I(t)| = 1 + (R(t) - L(t))\) gives
\[
  |\{(x,t) \in S \times T : x <_v t\}|
  = \sum_{t \in T} |I(t)|
  = \sum_{t \in T} \bigl(1 + (R(t) - L(t))\bigr)
  = |T| + \sum_{r=1}^{s-1} g_r. \qedhere
\]
\end{proof}

Define the auxiliary chain subsets
\[
  C_+ = \{y \in P : \{z \in P : z \ge_v y\} \text{ is a chain}\},\qquad
  Y_+ = S \cup C_+,
\]
and dually
\[
  C_- = \{y \in P : \{z \in P : z \le_v y\} \text{ is a chain}\},\qquad
  Y_- = T \cup C_-.
\]
Write \(\Gamma_\pm = \Gamma_{v|Y_\pm}\), \(b = \beta(\Gamma)\), and
\(b_\pm = \beta(\Gamma_\pm)\). Clearly \(T \subseteq C_+\) and
\(S \subseteq C_-\); when \(v\) satisfies Lemma~\ref{lem:local}(2), we also
have \(S \cap C_+ = \varnothing\) and \(T \cap C_- = \varnothing\)
(Figure~\ref{fig:poset-sets}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \foreach \panel/\offset/\heading/\rank in
      {0/0/{\(\Gamma\) on \(P\)}/{\(b=11-9+1=3\)},
       1/3.95/{\(\Gamma_+\) on \(Y_+\)}/{\(b_+=9-8+1=2\)},
       2/7.90/{\(\Gamma_-\) on \(Y_-\)}/{\(b_-=8-8+1=1\)}} {
    \begin{scope}[xshift=\offset cm]
      \node[fig label] at (1.44,3.00) {\heading};
      \foreach \i/\xx in {1/.18,3/1.40,7/2.70}
        \node[fig source] (v\i) at (\xx,0) {\i};
      \foreach \i/\xx in {6/.64,8/1.92,9/2.72}
        \node[fig sink] (v\i) at (\xx,2.35) {\i};
      \node[fig vertex] (v2) at (.18,1.16) {2};
      \ifnum\panel=2
        \node[fig omitted] at (.79,1.16) {4};
      \else
        \node[fig vertex] (v4) at (.79,1.16) {4};
        \foreach \a/\b in {1/4,3/4,4/6}
          \draw[fig edge] (v\a)--(v\b);
      \fi
      \ifnum\panel=1
        \node[fig omitted] at (1.42,1.16) {5};
        \draw[fig edge,figred] (v3) .. controls (1.80,.90) and (1.92,1.55) .. (v8);
      \else
        \node[fig vertex] (v5) at (1.42,1.16) {5};
        \foreach \a/\b in {3/5,5/6,5/8}
          \draw[fig edge] (v\a)--(v\b);
      \fi
      \foreach \a/\b in {1/2,2/6,3/9,7/8,7/9}
        \draw[fig edge] (v\a)--(v\b);
      \node[fig label] at (1.44,-.62) {\rank};
    \end{scope}
  }
  \node[fig label,text=figblue,left] at (-.16,0) {\(S\)};
  \node[fig label,text=figgreen,left] at (-.16,2.35) {\(T\)};
\end{tikzpicture}
\caption{Hasse diagrams for \(v=\pat{428361957}\), read from bottom to top.
The blue vertices are \(S\), and the green vertices are \(T\).
The dashed vertex in each restricted
diagram is the vertex omitted from its ground set. Vertex \(5\) has
incomparable sinks \(6,8\) above it, so \(5\notin Y_+\). Vertex \(4\) has
incomparable sources \(1,3\) below it, so \(4\notin Y_-\).
The red edge \(3\to8\) is a cover only after restriction to \(Y_+\).}
\label{fig:poset-sets}
\end{figure}

\begin{proposition}\label{prop:core-bound}
If \(w \in B_m\), \(|\rho(w)| \ge 3\), and \(G_{\rho(w)}\) is \(2\)-connected,
then
\[
  |\rho(w)| \le 15m - 3.
\]
\end{proposition}

\begin{proof}
Put \(v = \rho(w)\) and \(n = |v| \ge 3\). Since \(2m \le 15m - 3\) for all
\(m \ge 1\), we may assume \(n > 2m\), so Lemma~\ref{lem:average} gives
\(b = \beta(\Gamma) \le m\). For any \(Y \subseteq P\), either \(v|Y = v = w\)
(giving \(\beta(\Gamma_{v|Y}) = b \le m\)) or \(v|Y \prec w\) (giving
\(\beta(\Gamma_{v|Y}) \le F(v|Y) - 1 \le m - 1\) by Lemma~\ref{lem:coefficient}).
In particular, \(b_+ \le m\) and \(b_- \le m\). By Lemma~\ref{lem:local},
\(v\) also satisfies~(1) and~(2), so \(S \cap C_+ = \varnothing\) and
\(T \cap C_- = \varnothing\). Set \(s = |S|\); in Step~1, sums over
\(x <_v t\) range over pairs \((x,t) \in S \times T\) with \(x <_v t\).
We first prove \(|S| \le 2b_+ + b\).

\medskip
\noindent\textbf{Step 1. An exact formula for \(b_+\).}
For each \(y \in C_+\), the chain \(\{z \in P : z \ge_v y\} \subseteq C_+\) has
a unique sink \(t(y) \in T\) as its maximum. Since \(S\) is an antichain of
minimal elements disjoint from \(C_+\), no edge of \(\Gamma_+\) enters \(S\),
each \(y \in C_+ \setminus T\) has out-degree \(1\) in \(\Gamma_+\), and each
\(t \in T\) has out-degree \(0\). For \(x \in S\) and \(t \in T\) with
\(x <_v t\), let \(e(x,t)\) count edges \(x \to y\) in \(\Gamma_+\) with
\(t(y) = t\); any directed path from \(x\) to \(t\) in \(\Gamma_+\) starts
with such an edge, so \(e(x,t) \ge 1\).

Moreover, \(\Gamma_+\) is connected (\(c(\Gamma_+) = 1\)): every
\(y \in C_+\) connects to \(t(y) \in T\), every \(t \in T\) connects to the
nonempty interval \(I(t)\), and \(g_r \ge 1\) (Lemma~\ref{lem:intervals}(3))
joins \(x_r\) to \(x_{r+1}\) through a common sink. Counting vertices and
edges gives \(|V(\Gamma_+)| = s + |C_+|\), and by Lemma~\ref{lem:intervals}(4),
\[
  |E(\Gamma_+)| = (|C_+| - |T|) + \sum_{x <_v t} e(x,t),
  \qquad\text{and}\qquad
  \sum_{x <_v t} 1 = |T| + \sum_{r=1}^{s-1} g_r.
\]
Substituting into \(b_+ = |E(\Gamma_+)| - |V(\Gamma_+)| + 1\) yields
\[
  b_+ = \sum_{r=1}^{s-1} (g_r - 1) + \sum_{x <_v t} \bigl(e(x,t) - 1\bigr),
\]
where every summand is a nonnegative integer.

\medskip
\noindent\textbf{Step 2. Bounding \(S_K\) and \(S_{\mathrm{uniq}}\).}
Put \(K = \{r \in \{1,\ldots,s-1\} : g_r \ge 2\}\),
\(S_K = \{x_j \in S : j - 1 \in K \text{ or } j \in K\}\),
\(S_{\mathrm{uniq}} = \{x \in S \setminus S_K : |T(x)| = 1\}\), and
\(S_{\mathrm{rem}} = S \setminus (S_K \cup S_{\mathrm{uniq}})\)
(Figure~\ref{fig:sources}).

Fix \(x \in S_{\mathrm{uniq}}\) and let \(t\) be the unique sink in \(T(x)\).
By Lemma~\ref{lem:local}(2), \(\{z \in P : z \ge_v x\}\) is not a chain, so
some \(z \ge_v x\) has \(d^+(z) \ge 2\). Choose such a \(z\) maximal in
\(<_v\), with distinct upper covers \(y_1, y_2\) in \(\Gamma\). Then
\(y_1, y_2\) are incomparable in \(<_v\), and maximality of \(z\) implies
that every element above \(y_1\) or \(y_2\) has out-degree at most \(1\) in
\(\Gamma\); hence \(y_1, y_2 \in C_+\). Directed paths in \(\Gamma_+\) from
\(x\) to \(y_1\) and \(y_2\) begin with edges \(x \to u_1\) and
\(x \to u_2\). Since \(u_1 \in C_+\) has a chain upper set, \(y_1\) and
\(y_2\) cannot both lie above \(u_1\), forcing \(u_1 \ne u_2\). As
\(t(u_1) = t(u_2) = t\), we get \(e(x,t) \ge 2\). Step~1 therefore yields
\(|K| + |S_{\mathrm{uniq}}| \le b_+\), and thus
\[
  |S_K| + |S_{\mathrm{uniq}}| \le 2|K| + |S_{\mathrm{uniq}}| \le 2b_+.
\]

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \begin{scope}
    \node[fig label] at (1.50,3.02) {\(x_j \in S_K\)};
    \fill[figred!10,rounded corners=3pt] (.45,.18) rectangle (2.55,2.14);
    \node[fig source,minimum size=5.6mm] (xr) at (.55,0) {\(x_r\)};
    \node[fig source,minimum size=5.6mm] (xr1) at (2.45,0) {\(x_{r+1}\)};
    \node[fig sink,minimum size=5.6mm] (t1) at (.55,2.30) {\(t_1\)};
    \node[fig sink,minimum size=5.6mm] (t2) at (2.45,2.30) {\(t_2\)};
    \foreach \a/\b in {xr/t1,xr/t2,xr1/t1,xr1/t2}
      \draw[fig arrow,dashed] (\a) -- (\b);
    \node[fig label,text=figred] at (1.50,-.62) {\(g_r \ge 2\)};
  \end{scope}

  \begin{scope}[xshift=4.75cm]
    \node[fig label] at (1.50,3.02) {\(x \in S_{\mathrm{uniq}}\)};
    \node[fig source,minimum size=5.6mm] (x) at (1.50,0) {\(x\)};
    \node[fig omitted,minimum size=5.4mm] (z) at (1.50,.85) {\(z\)};
    \node[fig vertex,minimum size=5.4mm] (y1) at (.65,1.60) {\(y_1\)};
    \node[fig vertex,minimum size=5.4mm] (y2) at (2.35,1.60) {\(y_2\)};
    \node[fig sink,minimum size=5.6mm] (t) at (1.50,2.30) {\(t\)};
    \draw[fig arrow,dashed,gray!75] (x) -- (z);
    \draw[fig arrow,gray!75] (z) -- (y1);
    \draw[fig arrow,gray!75] (z) -- (y2);
    \draw[fig arrow,dashed] (y1) -- (t);
    \draw[fig arrow,dashed] (y2) -- (t);
    \draw[fig arrow,figred] (x) to[bend left=24] (y1);
    \draw[fig arrow,figred] (x) to[bend right=24] (y2);
    \node[fig label,text=figred] at (1.50,-.62) {\(e(x,t) \ge 2\)};
  \end{scope}

  \begin{scope}[xshift=9.50cm]
    \node[fig label] at (1.50,3.02) {\(x_j \in S_{\mathrm{rem}}\)};
    \draw[figblue!45,rounded corners=5pt,fill=figblue!5]
      (.08,.78) rectangle (2.92,2.76);
    \node[fig label,text=figblue] at (1.50,2.48) {\(U^+(x_j)\)};
    \node[fig source,minimum size=5.6mm] (xj) at (1.50,0) {\(x_j\)};
    \node[fig vertex,minimum size=5.6mm] (uj) at (.65,1.18) {\(u_j\)};
    \node[fig vertex,minimum size=5.6mm] (ujp) at (2.35,1.18) {\(u'_j\)};
    \node[fig sink,minimum size=5.0mm] (ta) at (.65,2.22) {};
    \node[fig sink,minimum size=5.0mm] (tb) at (2.35,2.22) {};
    \draw[fig arrow,dashed] (uj) -- (ta);
    \draw[fig arrow,dashed] (ujp) -- (tb);
    \draw[fig edge,figblue,thick] (uj) to[bend left=30]
      node[above=1pt,fig label,text=figblue] {\(W_j\)} (ujp);
    \draw[fig arrow,figred,dashed] (xj) --
      node[left=2pt,pos=.36,fig label,text=figred] {\(e_j\)} (uj);
    \draw[fig arrow] (xj) -- (ujp);
    \node[fig label] at (1.50,-.62) {\(e_j \in E_0,\; W_j \subset U^+(x_j)\)};
  \end{scope}
\end{tikzpicture}
\caption{The three classes of sources in Proposition~\ref{prop:core-bound}
(black dashed arrows denote directed paths in \(\Gamma\)).
Left: a source in \(S_K\) borders a gap \(r\) covered by at least two sinks
\(t_1,t_2\) (\(g_r\ge 2\)).
Middle: for \(x\in S_{\mathrm{uniq}}\) with unique sink \(t\) (illustrated
for \(x<_v z\)), omitting the maximal branching vertex \(z\notin Y_+\)
produces at least two outgoing edges from \(x\) into \(C_+\) in \(\Gamma_+\)
(red), giving \(e(x,t)\ge 2\); when \(z=x\), the covers \(x\to y_1,y_2\)
already lie in \(\Gamma_+\).
Right: for \(x_j\in S_{\mathrm{rem}}\), deleting the cover
\(e_j=(x_j\to u_j)\) (red dashed) leaves the cover \(x_j\to u'_j\) and an
undirected walk \(W_j\) inside \(U^+(x_j)\) joining \(u'_j\) to \(u_j\).}
\label{fig:sources}
\end{figure}

\medskip
\noindent\textbf{Step 3. Bounding \(S_{\mathrm{rem}}\) and \(|S| + |T|\).}
Fix \(x_j \in S_{\mathrm{rem}}\), so \(x_j \notin S_K\) and
\(|T(x_j)| \ge 2\). We first check that \(d^+(x_j) \ge 2\). If \(x_j \to u_1\)
were the unique outgoing edge of \(x_j\) in \(\Gamma\), then
Lemma~\ref{lem:local}(1) would give another incoming edge \(y \to u_1\)
(\(y \ne x_j\)), and hence a source \(x_i \le_v y <_v u_1\) with \(i \ne j\)
(since \(x_j \to u_1\) is a cover). Every \(t \in T(x_j)\) lies above \(u_1\),
so \(i, j \in I(t)\); by Lemma~\ref{lem:intervals}(2), every such \(I(t)\)
contains \(\{j-1, j\}\) if \(i < j\), and \(\{j, j+1\}\) if \(i > j\). Since
\(|T(x_j)| \ge 2\), this forces \(g_{j-1} \ge 2\) or \(g_j \ge 2\),
contradicting \(x_j \notin S_K\).

Pick two distinct out-neighbors \(u_j, u'_j\) of \(x_j\) in \(\Gamma\). Since
\(G_v\) is \(2\)-connected, \(G_v - x_j\) contains a path \(\pi\) from \(u'_j\)
to \(u_j\). Split \(\pi\) at its vertices in \(U^+(x_j)\) into minimal
subpaths between consecutive vertices \(q, q' \in U^+(x_j)\):
\begin{itemize}
\item If \(q\) and \(q'\) are adjacent in \(\pi\), they are comparable in
      \(<_v\), so a directed path between them in \(\Gamma\) stays in
      \(U^+(x_j)\).
\item Otherwise, the internal vertices \(p_1,\ldots,p_r\) lie outside
      \(\{x_j\} \cup U^+(x_j)\), so \(j \notin I(p_i)\) for each \(i\). By
      Lemma~\ref{lem:intervals}(2), each \(I(p_i)\) is a nonempty interval on
      one side of \(j\), and adjacent vertices in \(G_v\) have nested (hence
      intersecting) intervals; thus \(I(p_1),\ldots,I(p_r)\) all lie on the
      same side of \(j\). Suppose they lie in \(\{1,\ldots,j-1\}\) (the case
      \(\{j+1,\ldots,s\}\) is symmetric). Because \(q\) is adjacent to \(p_1\)
      with \(j \in I(q) \setminus I(p_1)\), comparability forces
      \(I(p_1) \subseteq I(q)\), whence \(\{j-1, j\} \subseteq I(q)\), and
      likewise \(\{j-1, j\} \subseteq I(q')\). Since \(x_j \notin S_K\), we
      have \(g_{j-1} = 1\), so a unique sink \(t_-\) covers \(\{j-1, j\}\);
      every sink above \(q\) or \(q'\) must equal \(t_-\), giving
      \(q, q' \le_v t_-\). Directed paths in \(\Gamma\) from \(q\) and \(q'\)
      to \(t_-\) stay in \(U^+(x_j)\) and join \(q\) to \(q'\) within
      \(U^+(x_j)\).
\end{itemize}
Concatenating these replacements yields an undirected walk \(W_j\) from
\(u'_j\) to \(u_j\) in \(\Gamma\) whose vertices all lie in \(U^+(x_j)\).

Now set \(e_j = (x_j \to u_j)\) for each \(x_j \in S_{\mathrm{rem}}\) and
\(E_0 = \{e_j : x_j \in S_{\mathrm{rem}}\}\). Because each \(e_j\) leaves
\(x_j\), the edges in \(E_0\) are pairwise distinct, so
\(|E_0| = |S_{\mathrm{rem}}|\). For each \(x_j \in S_{\mathrm{rem}}\), the
only edge of \(E_0\) leaving \(x_j\) is \(e_j\), so
\((x_j \to u'_j) \notin E_0\); moreover, every vertex of \(W_j\) lies in
\(U^+(x_j) \subseteq P \setminus S\), so no edge of \(W_j\) leaves \(S\) and
hence none belongs to \(E_0\). Thus \(x_j\) and \(u_j\) remain connected in
\(\Gamma \setminus E_0\). Since \(\Gamma\) is connected,
\(\Gamma \setminus E_0\) stays connected and has at least \(n - 1\) edges:
\[
  n - 1 + b - |S_{\mathrm{rem}}| = |E(\Gamma \setminus E_0)| \ge n - 1
  \implies |S_{\mathrm{rem}}| \le b.
\]
With Step~2, this gives \(|S| \le 2b_+ + b\). Because the reversal-complement
\(v^*\) (via \(p \mapsto n+1-p\)) reverses all edges of \(\Gamma\), induces
\(G_v \cong G_{v^*}\), swaps \(S\) with \(T\), \(Y_+\) with \(Y_-\), and
\(b_+\) with \(b_-\), and preserves \(b\) and both conditions of Lemma~\ref{lem:local}, applying
the same bound to \(v^*\) yields \(|T| \le 2b_- + b\), so
\[
  |S| + |T| \le 2(b_+ + b_-) + 2b.
\]

\medskip
\noindent\textbf{Step 4. From \(|S| + |T|\) to \(n\).}
Since \(|E(\Gamma)| = n - 1 + b\), every \(u \in P \setminus T\) has
\(d^+(u) \ge 1\), and every \(y \in P \setminus S\) has \(d^-(y) \ge 1\),
\begin{align*}
  \sum_{d^+(u)\ge 2} \bigl(d^+(u) - 1\bigr)
  &= |E(\Gamma)| - (n - |T|) = |T| + b - 1,\\
  \sum_{d^-(y)\ge 2} \bigl(d^-(y) - 1\bigr)
  &= |E(\Gamma)| - (n - |S|) = |S| + b - 1.
\end{align*}
By Lemma~\ref{lem:local}(1), every edge \(u \to y\) of \(\Gamma\) has
\(d^+(u) \ge 2\) or \(d^-(y) \ge 2\). Using \(d \le 2(d - 1)\) for every
integer \(d \ge 2\) gives
\[
  n - 1 + b = |E(\Gamma)|
  \le \sum_{d^+(u)\ge 2} d^+(u) + \sum_{d^-(y)\ge 2} d^-(y)
  \le 2(|T| + b - 1) + 2(|S| + b - 1).
\]
Rearranging yields
\[
  n \le 2(|S| + |T|) + 3b - 3
    \le 4(b_+ + b_-) + 7b - 3
    \le 4(m + m) + 7m - 3
    = 15m - 3. \qedhere
\]
\end{proof}

\section{Finiteness of the basis}\label{sec:finiteness}

We combine Proposition~\ref{prop:core-bound} with Lemma~\ref{lem:cut} to bound
\(|\rho(w)|\) uniformly for all \(w \in B_m\), and deduce Theorem~\ref{thm:main}
via Dickson's lemma.

\begin{lemma}\label{lem:core-restriction}
Let \(u \preceq w\). Then \(|\rho(u)| \le |\rho(w)|\).
\end{lemma}

\begin{proof}
Write \(u = w|U\) for \(U \subseteq \{1,\ldots,|w|\}\). Whenever a maximal
decreasing interval \(M\) of \(w\) meets \(U\), the entries of \(w\) on
\(M \cap U\) decrease. Between any two successive entries from \(M \cap U\)
there is no other selected entry in position or value order. Thus the
entries from \(M \cap U\) stay in a single maximal decreasing interval of \(u\), and
\(u\) has at most as many maximal decreasing intervals as \(w\), giving
\(|\rho(u)| \le |\rho(w)|\).
\end{proof}

\begin{lemma}\label{lem:core-split}
Under the hypotheses and notation of Lemma~\ref{lem:cut}, set
\(A = U_1 \setminus U_2\), \(Q = U_1 \cap U_2\), and
\(D = U_2 \setminus U_1\). Then
\[
  |\rho(w)| \le |\rho(w|A)| + |\rho(w|D)| + 3.
\]
\end{lemma}

\begin{proof}
Set \(u = w|(A \cup D)\). By Lemma~\ref{lem:cut}(2), \(A < D\) and
\(w(A) < w(D)\), so standardizing \(A \cup D\) places \(w|A\) in the first
\(|A|\) positions and values and \(w|D\) in the remaining \(|D|\) positions
and values; since \(u(|A|) < u(|A|+1)\), no maximal decreasing interval of
\(u\) crosses between them, giving
\(|\rho(u)| = |\rho(w|A)| + |\rho(w|D)|\). If \(Q = \varnothing\), then
\(u = w\) and the bound holds.

Assume now that \(Q \ne \varnothing\). By Lemma~\ref{lem:cut}(2), \(Q\) is a
single maximal decreasing interval of \(w\), so \(Q = [p, p']\) and
\(w(Q) = [c, d]\) are contiguous integer intervals. Let \(R_1,\ldots,R_k\) be
the remaining \(k = |\rho(w)| - 1\) maximal decreasing intervals of \(w\) in
position order. By the argument of Lemma~\ref{lem:core-restriction}, each
\(R_r\) lies in a single maximal decreasing interval of \(u\), so
\(|\rho(u)|\) equals \(k\) minus the number of indices
\(r \in \{1,\ldots,k-1\}\) for which \(R_r\) and \(R_{r+1}\) coalesce in
\(u\).

For such an \(r\), put \(i = \max R_r\) and \(j = \min R_{r+1}\). Since
\(i\) and \(j\) are consecutive in \(A \cup D\), coalescence in \(u\) means
that \(w(i) > w(j)\) and \(w(j), w(i)\) are consecutive in \(w(A \cup D)\).
Because \(R_r\) and \(R_{r+1}\) do not coalesce in \(w\), either
\(j > i + 1\) or \(w(i) > w(j) + 1\). In the first case, the nonempty open
interval \((i, j)\) lies in \(Q = [p, p']\) while \(i, j \notin [p, p']\),
forcing \(i = p - 1\) and \(j = p' + 1\). In the second case, the nonempty
open interval \((w(j), w(i))\) lies in \(w(Q) = [c, d]\) while
\(w(i), w(j) \notin [c, d]\), forcing \(w(j) = c - 1\) and
\(w(i) = d + 1\). Because \(r \mapsto \max R_r\) and \(w\) are injective,
each case holds for at most one \(r\). Thus at most two pairs coalesce,
giving
\(|\rho(w)| - 1 = k \le |\rho(u)| + 2 = |\rho(w|A)| + |\rho(w|D)| + 2\)
(cf.~\cite[Lemma~7.9]{LapidShusterman}, as deleting \(Q\) from \(w\)
corresponds to deleting a single entry from \(\rho(w)\)).
\end{proof}

\begin{theorem}\label{thm:all-cores}
For every positive integer \(m\) and every \(w \in B_m\), the descending core
satisfies \(|\rho(w)| \le 15m - 3\).
\end{theorem}

\begin{proof}
We proceed by strong induction on \(m \ge 1\). Fix \(m \ge 1\), let
\(w \in B_m\), and put \(v = \rho(w)\). If \(|v| \le 2\), then
\(|v| \le 15m - 3\) trivially; if \(|v| \ge 3\) and \(G_v\) is \(2\)-connected,
Proposition~\ref{prop:core-bound} gives \(|v| \le 15m - 3\).

Suppose \(|v| \ge 3\) and \(G_v\) is not \(2\)-connected, and let
\(U_1, U_2 \subsetneq \{1,\ldots,|w|\}\) be the subsets from
Lemma~\ref{lem:cut}. Since \(w|U_i \prec w \in B_m\), we have
\(F(w|U_i) \le m\) for \(i = 1, 2\), while evaluating Lemma~\ref{lem:cut}(1) at \(q = 1\) with
\(U = \{1,\ldots,|w|\}\) gives \(F(w|U_1)\,F(w|U_2) = F(w) > m\). Hence
\(F(w|U_i) \ge 2\) for \(i = 1, 2\) (forcing \(m \ge 2\)). Define
\[
  m_i = \min\bigl(F(w|U_i) - 1,\; \lfloor m/2 \rfloor\bigr)
  \qquad (i = 1, 2),
\]
so \(1 \le m_i \le \lfloor m/2 \rfloor \le m - 1\) and
\(F(w|U_i) \ge m_i + 1\). Moreover, \((m_1 + 1)(m_2 + 1) > m\): if
\(m_i = F(w|U_i) - 1\) for both \(i = 1, 2\), the product equals \(F(w) > m\),
and otherwise one factor is \(\lfloor m/2 \rfloor + 1\) and the other is at
least \(2\), giving \((m_1 + 1)(m_2 + 1) \ge 2(\lfloor m/2 \rfloor + 1) > m\).

Choose \(U'_i \subseteq U_i\) of minimum size with \(F(w|U'_i) > m_i\); then
\(w|U'_i \in B_{m_i}\). For \(U = U'_1 \cup U'_2\), since
\(U'_i \subseteq U \cap U_i\), pattern monotonicity and
Lemma~\ref{lem:cut}(1) at \(q = 1\) yield
\[
  F(w|U) = F(w|(U \cap U_1))\, F(w|(U \cap U_2))
  \ge F(w|U'_1)\, F(w|U'_2) \ge (m_1 + 1)(m_2 + 1) > m,
\]
forcing \(U = \{1,\ldots,|w|\}\) because \(w \in B_m\). Setting
\(A = U_1 \setminus U_2\) and \(D = U_2 \setminus U_1\), the inclusions
\(U'_i \subseteq U_i\) and \(U'_1 \cup U'_2 = \{1,\ldots,|w|\}\) imply
\(A \subseteq U'_1\) and \(D \subseteq U'_2\), so \(w|A \preceq w|U'_1\) and
\(w|D \preceq w|U'_2\). By Lemmas~\ref{lem:core-split}
and~\ref{lem:core-restriction} and the induction hypothesis on
\(w|U'_i \in B_{m_i}\),
\[
  |v| \le |\rho(w|A)| + |\rho(w|D)| + 3
      \le |\rho(w|U'_1)| + |\rho(w|U'_2)| + 3
      \le 2\bigl(15\lfloor m/2 \rfloor - 3\bigr) + 3
      \le 15m - 3. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Theorem~\ref{thm:all-cores}, only finitely many descending cores occur in
\(B_m\). Fix such a core \(v \in S_k\). Every permutation with core \(v\) has
the form \(v[\delta_{a_1},\ldots,\delta_{a_k}]\) for a unique tuple
\((a_1,\ldots,a_k) \in \Z_{\ge 1}^k\). Choosing \(a_i\) positions from the
\(i\)-th maximal decreasing interval shows that \(a_i \le a'_i\) for all
\(1 \le i \le k\) implies
\(v[\delta_{a_1},\ldots,\delta_{a_k}] \preceq v[\delta_{a'_1},\ldots,\delta_{a'_k}]\).
Because distinct elements of \(B_m\) are \(\preceq\)-incomparable, the
block-length vectors of elements in \(B_m\) with core \(v\) form an antichain
in \(\Z_{\ge 1}^k\), which is finite by Dickson's lemma \cite{Dickson}. Taking
the union over the finitely many cores \(v\) shows that \(B_m\) is finite, and
\(\KL_m = \Av(B_m)\) completes the proof.
\end{proof}

\section{Concluding remarks}\label{sec:remarks}

We record three open directions suggested by Theorem~\ref{thm:main} and its
proof.

\begin{enumerate}
\item \emph{Effectivity.} Theorem~\ref{thm:all-cores} bounds the descending
core size explicitly by \(|\rho(w)| \le 15m - 3\) for all \(w \in B_m\), but
the passage from a fixed core to block lengths via Dickson's lemma in the proof
of Theorem~\ref{thm:main} is non-effective. Beyond \(|B_1| = 2\)
\cite{LakshmibaiSandhya} and \(|B_2| = 66\) \cite[Theorem~A.1]{Woo}, finding an
explicit upper bound on \(\max_{w \in B_m} |w|\) or an algorithm guaranteed to
compute \(B_m\) for arbitrary \(m \ge 1\) remains open.

\item \emph{Sharpness of the core bound.} The linear constant \(15\) in
Theorem~\ref{thm:all-cores} was chosen to keep the argument transparent rather
than optimal. Determining the true growth rate and optimal leading constant of
\(\max_{w \in B_m} |\rho(w)|\) as a function of \(m\) is open.

\item \emph{Other Weyl groups.} Billey and Braden's pattern monotonicity theorem
\cite{BilleyBraden} applies to all finite Weyl groups, and
Lemma~\ref{lem:hecke} holds in arbitrary Coxeter groups
(Remark~\ref{rem:hecke-general}). Extending Theorem~\ref{thm:main} to other
classical Weyl groups would require substitutes for the type-\(A\)
inversion-graph arguments of Sections~\ref{sec:linear}--\ref{sec:core-bound}.
\end{enumerate}

\appendix
\section{Geometric proof of Lemma~\ref{lem:hecke}}\label{sec:geometric-appendix}

\subsection{Parabolic decompositions and Schubert varieties}

Fix \(S_n\), \(S\), \(W_K\), and \(w_K\) as in Section~\ref{sec:product}, and
recall \(\mathcal{F}\), \(B\), \(x_y\), and \(X_w\) from
Section~\ref{sec:intro}. For \(b \in S_n\), let
\(\operatorname{supp}(b) \subseteq S\) be the set of simple reflections
appearing in a reduced expression for \(b\). For \(K \subseteq S\), put
\(W^K = \{b \in S_n : D_R(b) \cap K = \varnothing\}\) (minimum-length
representatives of cosets \(b W_K\)). The \emph{parabolic decomposition} of
\(z \in S_n\) relative to \(K\) is \(z = bd\) with \(b \in W^K\) and
\(d \in W_K\); it satisfies the \emph{Billey--Postnikov criterion} if
\(\operatorname{supp}(b) \cap K \subseteq D_L(d)\)
\cite[Proposition~4.2]{RichmondSlofstra}.

Let \(\mathcal{F}^K\) be the partial flag variety obtained from \(\mathcal{F}\)
by omitting the subspaces of dimensions \(i\) with \(s_i \in K\), and let
\(\pi_K : \mathcal{F} \to \mathcal{F}^K\) be the projection. Put
\(e_K = \pi_K(x_e)\) and \(X_b^K = \overline{B \cdot \pi_K(x_b)}\) for
\(b \in W^K\). When \(z = bd\) satisfies the Billey--Postnikov criterion
relative to \(K\), the restriction \(\pi_K|_{X_z} : X_z \to X_b^K\) is
Zariski locally trivial with fiber \(X_d\), and its fiber over \(e_K\) is
\(X_d \subseteq X_z\) \cite[Theorem~3.3 and Proposition~4.7]{RichmondSlofstra}.

Let \(P_K\) be the stabilizer of \(e_K\) in \(\mathrm{GL}_n(\mathbb{C})\)
and \(G_K \le P_K\) its block-diagonal Levi subgroup (with blocks cut between
\(i\) and \(i+1\) where \(s_i \notin K\)). For \(K \subseteq S\),
\(X_{w_K} = \pi_K^{-1}(e_K) = P_K \cdot x_e \cong P_K/B \cong G_K/(B \cap G_K)\)
is a product of complete flag varieties, hence smooth.

\subsection{Proof of the product formula}

\begin{proof}[Geometric proof of Lemma~\ref{lem:hecke}]
Let \(v = bd\) be the parabolic decomposition relative to \(K\). Since
\(v \in W_J\) and \(d \in W_K \subseteq W_J\), we have \(b \in W_J \cap W^K\).
For \(s \in K\), length additivity gives \(\ell(vs) - \ell(v) = \ell(ds) - \ell(d)\),
so \(K \subseteq D_R(d)\) and hence \(d = w_K\). Since \(w_K^2 = e\), put
\(z = v w_K u = bu\) and \(L = \operatorname{supp}(b)\). As \(b \in W_J\), we
have \(D_R(b) \subseteq L \subseteq J\), so
\(D_R(b) \cap I = D_R(b) \cap K = \varnothing\) and \(b \in W^I\). Moreover,
\(L \cap I = L \cap K\), so the Billey--Postnikov criterion holds for
\(z = bu\) relative to \(I\) and for \(v = b w_K\) relative to \(K\):
\[
  L \cap I = L \cap K \subseteq K \subseteq D_L(u),
  \qquad
  L \cap K \subseteq D_L(w_K) = K.
\]
Hence \(\pi_I|_{X_z} : X_z \to X_b^I\) and \(\pi_K|_{X_v} : X_v \to X_b^K\)
are Zariski locally trivial with fibers \(X_u\) and \(X_{w_K}\) over \(e_I\)
and \(e_K\), respectively.

Because \(b \in W_L\), its permutation matrix lies in \(G_L\). Put
\(B_L = B \cap G_L\). For \(M \in \{I, K\}\), \(G_L \cap P_M\) is the
standard parabolic subgroup of \(G_L\) indexed by \(L \cap M\), so
\(L \cap I = L \cap K\) yields \(G_L \cap P_I = G_L \cap P_K\); denote this
subgroup by \(R\). In \(G_L/R\), set \(Y = \overline{B_L \cdot bR}\) and
\(y_e = R\). By Richmond and Slofstra's Levi isomorphism
\cite[Lemma~4.8]{RichmondSlofstra}, \(gR \mapsto g \cdot e_M\) restricts to an
isomorphism \(\iota_M : Y \xrightarrow{\sim} X_b^M\) sending \(y_e\) to
\(e_M\) for \(M \in \{I, K\}\). Setting
\(\varphi_I = \iota_I^{-1} \circ (\pi_I|_{X_z})\) and
\(\varphi_K = \iota_K^{-1} \circ (\pi_K|_{X_v})\) gives the diagram:
\par\smallskip
{\centering
\begin{tikzpicture}[x=1cm,y=.85cm]
  \node (z) at (-2.9,1.05) {\(X_z\)};
  \node (v) at (2.9,1.05) {\(X_v\)};
  \node (y) at (0,0) {\(Y\)};
  \draw[fig arrow] (z) -- node[above] {\(\varphi_I\)} (y);
  \draw[fig arrow] (v) -- node[above] {\(\varphi_K\)} (y);
  \node[fig label] at (-3.1,.22) {\(\varphi_I^{-1}(y_e)=X_u\)};
  \node[fig label] at (3.1,.22) {\(\varphi_K^{-1}(y_e)=X_{w_K}\)};
\end{tikzpicture}\par}
\smallskip

Choose a Zariski open neighborhood \(N \subseteq Y\) of \(y_e\) with
trivializations \(\theta_I : \varphi_I^{-1}(N) \xrightarrow{\sim} N \times X_u\)
and \(\theta_K : \varphi_K^{-1}(N) \xrightarrow{\sim} N \times X_{w_K}\)
compatible with projection \(\operatorname{pr}_1\) to \(N\). Identifying
\(\{y_e\} \times X_u \cong X_u\) and \(\{y_e\} \times X_{w_K} \cong X_{w_K}\),
the restrictions over \(y_e\) yield automorphisms \(\alpha_I\) of \(X_u\)
and \(\alpha_K\) of \(X_{w_K}\); replacing \(\theta_M\) with
\((\operatorname{id}_N \times \alpha_M^{-1}) \circ \theta_M\) ensures
that both \(\theta_I\) and \(\theta_K\) send \(x_e\) to \((y_e, x_e)\).

For an irreducible complex variety \(V\), let \(\mathrm{IC}_V\) be its
perverse intersection complex over \(\mathbb{Q}\), so the stalk cohomology of
\(\mathrm{IC}_V[-\dim V]\) gives the local grading of Section~\ref{sec:intro}
(and equals \(\mathbb{Q}\) in degree \(0\) at a smooth point). Because
\(\mathrm{IC}_{V_1 \times V_2}[-\dim(V_1 \times V_2)]\) is the external
tensor product of \(\mathrm{IC}_{V_1}[-\dim V_1]\) and
\(\mathrm{IC}_{V_2}[-\dim V_2]\) \cite[\S4.2.8]{BBD}, stalk cohomology over \(\mathbb{Q}\)
takes the graded tensor product at the two points. Since \(X_{w_K}\) is
smooth, the trivialization \(N \times X_{w_K}\) identifies the normalized
stalk cohomology of \(Y\) at \(y_e\) with that of \(X_v\) at \(x_e\) (so its
odd-degree groups vanish and its even-degree Poincar\'e polynomial is
\(P_v(q)\)). The trivialization \(N \times X_u\) then yields
\(P_{v w_K u}(q) = P_z(q) = P_v(q) P_u(q)\).
\end{proof}

\printbibliography
\end{document}